\documentclass[a4paper,11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt,headsep=9mm,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.93]{inconsolata}
\usepackage{microtype,booktabs,graphicx,array,enumitem,xcolor,fancyhdr,titlesec,needspace}
\definecolor{ink}{HTML}{1C3041}
\definecolor{teal}{HTML}{105F5A}
\definecolor{rust}{HTML}{9A401B}
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={The unique ground state of the thirteen-particle Lennard-Jones cluster},
pdfsubject={Global minimization, rigidity and a Lean 4 proof},
pdfauthor={Henry He},pdfkeywords={Lennard-Jones, icosahedron, global optimization, Lean, energy minimization}]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\title{The unique ground state of the thirteen-particle Lennard--Jones cluster}
\author{Henry He}
\date{1 January 2027}
\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em}
\item[]\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\renewcommand{\subsectionmark}[1]{}

\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\thepage}}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2ex plus .6ex minus .3ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .6ex minus .3ex}{.65ex}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\hd}[1]{\par\needspace{3.5\baselineskip}\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Ico}{\mathcal I}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\iu}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\gh}{https://github.com/lefttosolve2/open-math-agents}

\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=1pt}
\begin{document}
\thispagestyle{first}
\pdfbookmark[0]{The thirteen-particle Lennard-Jones cluster}{title}
\begin{center}
{\color{ink}\fontsize{20}{24}\selectfont\bfseries
The unique ground state of the\\[2pt] thirteen-particle Lennard--Jones cluster\par}
\medskip
{\large\bfseries Henry He}\quad{\small Beijing Institute of Technology}\par
\vspace{2pt}
{\small\href{mailto:1120242239@bit.edu.cn}{1120242239@bit.edu.cn}\quad\textperiodcentered\quad
\href{https://orcid.org/0009-0002-4021-070X}{ORCID 0009-0002-4021-070X}\quad\textperiodcentered\quad
1 January 2027}
\end{center}
\smallskip
\begin{abstract}
We give a Lean 4 proof that the Lennard--Jones energy with pair potential $4(d^{-12}-d^{-6})$ has minimum $-287282/6481$ among configurations of thirteen distinct points in three-dimensional Euclidean space. Equality holds exactly for a regular icosahedron of circumradius $(19443/12128)^{1/6}$ together with its center, up to isometry and relabeling. The main step is to locate a central particle without assuming symmetry. A shortest-bond variation gives a separation bound. A smoothed geometric median yields a balance identity that reduces the exclusion of configurations without a suitable center to seven inequalities in two radii and one cosine. A sharp bound around that particle forces all twelve radii to agree. Lean checks the finite certificates as part of the proof.
\end{abstract}
\section{The result and its scope}\label{sec:intro}
Consider thirteen distinct sites $X=(x_1,\ldots,x_{13})$ in $\R^3$. Set
\begin{equation}\label{eq:energy}
 d_{ij}=\norm{x_i-x_j},\qquad v(d)=4(d^{-12}-d^{-6}),\qquad
 E(X)=\sum_{1\le i<j\le13}v(d_{ij}).
\end{equation}
Each unordered pair contributes once. Denote by $\Ico(R)$ a fixed labeling of the origin and the twelve vertices of a regular icosahedron of circumradius $R>0$ centered at the origin. Put
\[
 B=\frac{12128}{19443},\qquad \rho=B^{-1/6},\qquad K=\frac{287282}{6481}.
\]
\begin{theorem}[Global optimality and rigidity]\label{thm:main}
Every such $X$ satisfies
\[
                        E(X)\ \ge\ -K=-44.326801419534\ldots .
\]
Equality holds if and only if there are a permutation $\sigma\in S_{13}$ and a single affine Euclidean isometry $T$ of $\R^3$ such that
\[
 x_i=T\bigl(\Ico(\rho)_{\sigma(i)}\bigr) \qquad (1\le i\le 13).
\]
\end{theorem}
The isometry may reverse orientation. Competitors have no prescribed center, diameter or symmetry. The energy convention $d^{-12}-2d^{-6}$ used in some references gives the same energies when lengths in~\eqref{eq:energy} are divided by $2^{1/6}$.

The proof also gives a quantitative conclusion for a restricted low-energy set. Let
$\Delta(X)=E(X)+K$. All distances in the following statement are in the units of~\eqref{eq:energy}.
\begin{corollary}[Localization]\label{thm:near}
Suppose $\operatorname{diam}X\le27/2$, $d_{ij}^6\ge41/50$ for $i\ne j$, and
$\Delta(X)<78\cdot10^{-7}$. There is an index $c$ such that, writing $r_i=d_{ci}$ for $i\ne c$,
\begin{equation}\label{eq:local}
 \frac{13}{20}\le\left(\frac{\rho}{r_i}\right)^6\le\frac{21}{10},
 \qquad 10\sum_{\substack{i<j\\ i,j\ne c}}
 \left(\frac{(r_i-r_j)^2}{2r_i r_j}\right)^2\le\Delta(X).
\end{equation}
\end{corollary}
The estimate controls radial spread without a force-balance assumption.

\subsection{Context and previous work}\label{sec:context}
The centered icosahedron is a classical candidate in cluster physics~\cite{hp}. Wales and Doye~\cite[Table~I]{wd} report a numerical energy of $-44.326801$. Jung~\cite{jung} compares its optimal scale with that of the cuboctahedron. The exact value also appears in the community problem~\cite{statement}. Optimizing the scale takes one variable (Section~\ref{sec:compact}). The difficulty is to rule out every competing shape, including those that tie the candidate.

Barr\'on-Romero~\cite{br} claimed global optimality and uniqueness. Equation~(2) in Section~III of the open preprint fits energy to a bond count. At $36$ bonds it gives $-39.99854$, above the ABC value $-40.8845$ in Table~IV. Thus the fitted value alone cannot bound all such energies from below. A polyhedral count would also require a reduction covering arbitrary competing configurations.

\hd{Related results for thirteen particles}
The public Lean proofs of attainment and uniqueness~\cite{pr,prunique} appeared on 28 December 2026. Kat~\cite[Theorems~1.1 and~1.2]{kat} cites those proofs and gives another proof using geometric reinsertion and a weighted centroid. His stability theorem controls displacement of the whole cluster for energy excess up to $0.02$. His radius in pair-minimum units is $\rho/2^{1/6}$. Lee and Lim~\cite{leelim} have also released two integer certificates for a study of the sharp bound and quantitative rigidity. Corollary~\ref{thm:near} here concerns radial spread under explicit diameter and separation bounds. The formal proof below uses a smoothed median and checks the seven exclusion inequalities within Lean.

For smaller clusters, Kuznetsov and Sahinidis~\cite{ks} report deterministic solver results for five and six particles. Shen~\cite{shen} and Li~\cite{li} treat seven. Hu~\cite{hu} treats eight, and the consolidated FormalChem study~\cite{fc} treats eight and nine. Our proof uses no smaller-cluster optimum.

Positive kernels and interpolation also occur in spherical energy bounds~\cite{ck} and exact packing certificates~\cite{dlm}. Here the radii can vary independently and the pair potential changes monotonicity. We use separate estimates inside and outside a narrow radial range.

\subsection{Strategy and public proofs}\label{sec:strategy}
Projection compression gives existence and a diameter bound. A variation at a shortest bond gives separation. Two different centers then enter the argument.
\begin{enumerate}
\item If an \emph{atom} sees the other sites in the annulus in~\eqref{eq:local}, the number of angular pairs above a threshold selects a sharp spherical harmonic inequality. A positive remainder pays for unequal radii (Section~\ref{sec:ring}).
\item A \emph{point of space} minimizing a smoothed sum of distances provides a weighted balance identity. Unless a nearby atom gives the desired annulus, a second family of bounds gives $\Delta(X)\ge78\cdot10^{-7}$ (Sections~\ref{sec:median} and~\ref{sec:roots}).
\end{enumerate}
The second estimate finds an atom to which the first applies. Only the first has to be sharp. Its equality conditions specify the angular products, which determine the entire cluster (Section~\ref{sec:rigid}).

The community question~\cite{statement} asks for attainment. Appendix~\ref{sec:repro} maps the stronger classification and the conditional estimate to their Lean statements. The source archive includes the integer data and an independent arithmetic check.

\section{The candidate and existence of a minimizer}\label{sec:compact}
\subsection{The four distances}
Write $\phi=(1+\sqrt5)/2$. Take the twelve vectors
\[
 (0,\pm 1,\pm\phi),\qquad (\pm1,\pm\phi,0),\qquad(\pm\phi,0,\pm1),
\]
with independent signs, multiply by $R/\sqrt{1+\phi^2}$ and adjoin the origin. For $R>0$ they give thirteen distinct points. By $\phi^2=\phi+1$, each shell direction has one antipode and five neighbors of each inner product $\pm1/\sqrt5$. Counting from each vertex and dividing by two on the shell gives the following table. Figure~\ref{fig:geometry} records the same count as a distribution of inner products.
\[
\begin{array}{c|rrrr}
 d^2/R^2&1&2-2/\sqrt5&2+2/\sqrt5&4\\ \hline
 \text{multiplicity}&12&30&30&6 .
\end{array}
\]
In particular the reciprocals of the two irrational entries are $(5\pm\sqrt5)/8$. Their cubes sum to $25/32$ and their sixth powers to $1125/2048$. Substitution and completion of the square give
\begin{align}
 E(\Ico(R))
 &=4\left(\frac{58329}{2048}R^{-12}-\frac{1137}{32}R^{-6}\right) \notag\\
 &=-K+\frac{58329}{512}\bigl(R^{-6}-B\bigr)^2. \label{eq:ico}
\end{align}
The minimum within this family is $-K$, attained at $\rho=1.08183828855\ldots$.

\begin{figure}[htbp]
\centering
\resizebox{.97\linewidth}{!}{%
\begin{tikzpicture}[x=1bp,y=1bp,line cap=round]
\path[use as bounding box] (0,0) rectangle (436,157);
\definecolor{figpole}{HTML}{AD4517}
\definecolor{figpos}{HTML}{16766B}
\definecolor{figneg}{HTML}{384E68}
\definecolor{figanti}{HTML}{26374A}
\definecolor{figback}{HTML}{99A8B3}
\definecolor{figedge}{HTML}{465968}
\definecolor{figrule}{HTML}{C7D2D9}
\definecolor{figaxis}{HTML}{AEBFC7}
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,125.5651) -- (121.8715,49.8541);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,125.5651) -- (129.5990,137.0194);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,125.5651) -- (60.4010,142.4836);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,125.5651) -- (167.5898,79.7712);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,125.5651) -- (55.6252,88.6125);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,49.8541) -- (129.5990,14.5164);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,49.8541) -- (60.4010,19.9806);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,49.8541) -- (167.5898,79.7712);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (121.8715,49.8541) -- (55.6252,88.6125);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (60.4010,142.4836) -- (55.6252,88.6125);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (60.4010,19.9806) -- (55.6252,88.6125);
\draw[figback,line width=0.72bp,dash pattern=on 2.1bp off 2.5bp] (22.4102,77.2288) -- (55.6252,88.6125);
\draw[figedge,line width=1bp] (68.1285,107.1459) -- (68.1285,31.4349);
\draw[figedge,line width=1bp] (68.1285,107.1459) -- (129.5990,137.0194);
\draw[figedge,line width=1bp] (68.1285,107.1459) -- (60.4010,142.4836);
\draw[figedge,line width=1bp] (68.1285,107.1459) -- (134.3748,68.3875);
\draw[figedge,line width=1bp] (68.1285,107.1459) -- (22.4102,77.2288);
\draw[figedge,line width=1bp] (68.1285,31.4349) -- (129.5990,14.5164);
\draw[figedge,line width=1bp] (68.1285,31.4349) -- (60.4010,19.9806);
\draw[figedge,line width=1bp] (68.1285,31.4349) -- (134.3748,68.3875);
\draw[figedge,line width=1bp] (68.1285,31.4349) -- (22.4102,77.2288);
\draw[figedge,line width=1bp] (129.5990,137.0194) -- (60.4010,142.4836);
\draw[figedge,line width=1bp] (129.5990,137.0194) -- (134.3748,68.3875);
\draw[figedge,line width=1bp] (129.5990,137.0194) -- (167.5898,79.7712);
\draw[figedge,line width=1bp] (129.5990,14.5164) -- (60.4010,19.9806);
\draw[figedge,line width=1bp] (129.5990,14.5164) -- (134.3748,68.3875);
\draw[figedge,line width=1bp] (129.5990,14.5164) -- (167.5898,79.7712);
\draw[figedge,line width=1bp] (60.4010,142.4836) -- (22.4102,77.2288);
\draw[figedge,line width=1bp] (60.4010,19.9806) -- (22.4102,77.2288);
\draw[figedge,line width=1bp] (134.3748,68.3875) -- (167.5898,79.7712);
\draw[white,line width=2.4bp] (60.4010,19.9806) -- (129.5990,137.0194);
\draw[figpole,line width=0.94bp,dash pattern=on 3bp off 2.2bp] (60.4010,19.9806) -- (129.5990,137.0194);
\draw[draw=white,fill=figneg,line width=0.65bp] (121.8715,49.8541) circle[radius=3.7437bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (55.6252,88.6125) circle[radius=3.7518bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (121.8715,125.5651) circle[radius=3.8578bp];
\draw[draw=white,fill=figanti,line width=0.65bp] (60.4010,19.9806) circle[radius=4.0595bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (167.5898,79.7712) circle[radius=4.2311bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (60.4010,142.4836) circle[radius=4.2443bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (129.5990,14.5164) circle[radius=4.3557bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (22.4102,77.2288) circle[radius=4.3689bp];
\draw[draw=white,fill=figpole,line width=0.65bp] (129.5990,137.0194) circle[radius=4.5405bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (68.1285,31.4349) circle[radius=4.7422bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (134.3748,68.3875) circle[radius=4.8482bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (68.1285,107.1459) circle[radius=4.8563bp];
\draw[draw=figpole,fill=white,line width=1.2bp] (95.0000,78.5000) circle[radius=5.0000bp];
\draw[draw=figpole,fill=figpole,line width=0.3bp] (95.0000,78.5000) circle[radius=2.1000bp];
\draw[figrule,line width=0.6bp] (198.0000,10.0000) -- (198.0000,147.0000);
\draw[figaxis,line width=0.55bp] (251.0000,143.5000) -- (377.0000,143.5000);
\draw[draw=white,fill=figpole,line width=0.65bp] (314.0000,143.5000) circle[radius=4.3000bp];
\node[anchor=east,inner sep=0] at (238,143.5000) {$1$};
\node[anchor=west,inner sep=0] at (388,143.5000) {\small pole};
\draw[figaxis,line width=0.55bp] (251.0000,107.5689) -- (377.0000,107.5689);
\draw[draw=white,fill=figpos,line width=0.65bp] (268.0000,107.5689) circle[radius=4.3000bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (291.0000,107.5689) circle[radius=4.3000bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (314.0000,107.5689) circle[radius=4.3000bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (337.0000,107.5689) circle[radius=4.3000bp];
\draw[draw=white,fill=figpos,line width=0.65bp] (360.0000,107.5689) circle[radius=4.3000bp];
\node[anchor=east,inner sep=0] at (238,107.5689) {$p$};
\node[anchor=west,inner sep=0] at (388,107.5689) {\small five};
\draw[figaxis,line width=0.55bp] (251.0000,49.4311) -- (377.0000,49.4311);
\draw[draw=white,fill=figneg,line width=0.65bp] (268.0000,49.4311) circle[radius=4.3000bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (291.0000,49.4311) circle[radius=4.3000bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (314.0000,49.4311) circle[radius=4.3000bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (337.0000,49.4311) circle[radius=4.3000bp];
\draw[draw=white,fill=figneg,line width=0.65bp] (360.0000,49.4311) circle[radius=4.3000bp];
\node[anchor=east,inner sep=0] at (238,49.4311) {$-p$};
\node[anchor=west,inner sep=0] at (388,49.4311) {\small five};
\draw[figaxis,line width=0.55bp] (251.0000,13.5000) -- (377.0000,13.5000);
\draw[draw=white,fill=figanti,line width=0.65bp] (314.0000,13.5000) circle[radius=4.3000bp];
\node[anchor=east,inner sep=0] at (238,13.5000) {$-1$};
\node[anchor=west,inner sep=0] at (388,13.5000) {\small antipode};
\draw[figpole,line width=0.85bp,dash pattern=on 3.5bp off 2bp] (251.0000,92.0200) -- (377.0000,92.0200);
\node[anchor=east,inner sep=0,rust] at (238,92.0200) {$\theta$};
\end{tikzpicture}}
\caption{Left, an orthogonal projection of the model, with its center circled and a diameter highlighted. Right, the twelve shell directions grouped by inner product with the chosen pole. Here $p=1/\sqrt5$ and $\theta=26/125$. Excluding the pole, exactly five directions lie above the threshold, giving $12\cdot5/2=30$ unordered pairs.}
\label{fig:geometry}
\end{figure}

\subsection{Compactness by projection compression}
\begin{lemma}\label{lem:diam}
A global minimizer exists. Every global minimizer has diameter at most $27/2$.
\end{lemma}
\begin{proof}
Fix a unit direction and order all thirteen projections. Replace every consecutive gap larger than $9/8$ by $9/8$, leaving the components perpendicular to the direction unchanged. Translate so that the first new projection is zero. The projected range is now at most $12(9/8)=27/2$.

No distance increases. If a distance changes, the corresponding pair straddled at least one compressed gap. Its new distance is therefore at least $9/8$. Since $(9/8)^6>2$ and $v'(d)=24(d^6-2)/d^{13}$, each such change strictly decreases its energy. No collision occurs. This construction also works with ties.

\par
Compress along three orthogonal coordinate axes. All points lie in $[0,27/2]^3$, hence in the closed ball of radius $24$. A configuration of nonpositive energy satisfies
\[
 \sum_{i<j}(2d_{ij}^{-6}-1)^2=E(X)+78\leq78.
\]
Since $(2(4/3)^6-1)^2>78$, every distance is at least $3/4$.
The closed subset of the product of the thirteen balls defined by these lower distance constraints is compact. It contains a negative-energy trial by~\eqref{eq:ico}, after compression if needed. The energy is continuous there and has a minimum. Compression sends any negative-energy competitor into this set without increasing its energy. The minimum is consequently global.

Finally, if a bond at \emph{any} global minimizer were longer than $27/2$, compression along it would strictly improve the energy. Thus
\begin{equation}\label{eq:diam}
 \operatorname{diam} X \leq 27/2\qquad\text{at a global minimum}.
\end{equation}

\end{proof}

\section{Separation at a shortest bond}\label{sec:bond}
A short bond creates a large repulsive force. To compare it with the forces from the other eleven sites, move the two endpoints apart and give the other sites an affine velocity field. The individual pair estimates needed for this comparison are too costly if we simply discard their angular dependence. A positive semidefinite kernel lets us retain part of it when summing.

\begin{lemma}\label{lem:bond}
At a stationary configuration of thirteen distinct sites, the shortest distance $d$ satisfies $d^6>41/50$.
\end{lemma}
\begin{proof}

Put $q=d^6$ and suppose that $q\leq41/50$. Translate and scale by $1/d$ so the ends of a shortest bond have coordinates $0,e$ with $\norm e=1$. Write $x,y$ for positions in these scaled coordinates, $t=\norm{x-y}^2$ and $z=\ip{x-y}{e}$. For a velocity field $U$ on the thirteen points set
\[
 w_q(t)=\frac{qt^3-2}{(2-q)t^7},\qquad
 F(x,y)=w_q(t)\ip{x-y}{U(x)-U(y)}.
\]
The points are distinct and so admit all sufficiently small perturbations along any fixed velocity field. Differentiating $v(d\sqrt t)$ shows that $\sum_{x\ne y}F(x,y)=0$, where the sum is ordered. Indeed the derivative of the ordered double sum in scaled coordinates has the common factor $24(2-q)/d^{12}>0$.

Take
\begin{align*}
 U(0)&=-10000e,\qquad U(e)=10000e,\\
 U(x)&=1220x+\bigl(6240\ip xe-3730\bigr)e
       &&(x\ne 0,e).
\end{align*}
Call the remaining eleven sites the external sites. We will prove two estimates,
\begin{align}
 F(x,0)+F(x,e)&\leq602 &&\text{for an external site},\label{eq:site}\\
 F(x,y)+480\,M(x,y)&\leq195 &&\text{for distinct external sites},\label{eq:pair}\\
 M(x,y)&=\frac{\cos(249z/100)}{[1+(119t-98z^2)/300]^3}.\notag
\end{align}
The advantage of retaining $M$ appears only on summation.

\hd{Positivity of the auxiliary kernel}
Scale the axial component of $x$ by $\sqrt{21/300}$ and the perpendicular components by $\sqrt{119/300}$. Denote the resulting vector by $a_x$. Then
$\norm{a_x-a_y}^2=(119t-98z^2)/300$. The kernel $(1+\norm{a_x-a_y}^2)^{-3}$ is positive semidefinite. One way to see this is to write
\[
 (1+s)^{-3}=\tfrac12\int_0^\infty r^2e^{-r}e^{-rs}\,\dd r .
\]
Each Gaussian is positive semidefinite by expanding $\exp(2r\ip{a_x}{a_y})$ into Gram kernels and multiplying each row and column by the corresponding Gaussian factor. The cosine of a difference is a sum of two rank-one kernels. Their product with the reciprocal kernel is positive semidefinite, by tensor products or by factoring the cosine. Hence the sum of $M$ over all ordered external pairs, with diagonal, is nonnegative.

\hd{The contradiction}
Since $M(x,x)=1$, the external off-diagonal sum of $M$ is at least $-11$. The two ordered terms for the shortest bond total $-40000$. Consequently~\eqref{eq:site} and~\eqref{eq:pair} give
\[
 0=\sum_{x\ne y}F(x,y)\leq -40000+11(10\cdot195+480+2\cdot602)=-26.
\]
Sections~\ref{sec:site} and~\ref{sec:pair} prove the two estimates used here.
\end{proof}

\hd{Choice of velocity and kernel}
To explain the constants, divide the displayed velocities by $20000$. The two anchors then have velocities $\pm e/2$, and the field elsewhere has axial slope $.373$ about the midpoint and transverse slope $.061$. Write $S$ for a uniform bound on the sum of the two anchor interactions of a site, and $P$ for a bound on the work of an external pair plus $\lambda M$. In these units the objective is
\[
                         11S+55P+\tfrac{11}{2}\lambda<1.
\]
The last term accounts for the kernel diagonal. A search at $q=41/50$ optimized smoothed maxima on sampled configurations, using
$\cos(fz)/(1+(cz^2+b(t-z^2))/3)^3$.
The rounded parameters are $\lambda=.024$, $c=.21$, $b=1.19$ and $f=2.49$. The rigorous bounds $S=.0301$ and $P=.00975$ give $.99935$ on the left. The sampling does not enter the proof.

\subsection{The two interactions with the anchors}\label{sec:site}
For $t\ge1$ and $0\le q\le41/50$, the coefficient $w_q(t)$ is nondecreasing in $q$. On this domain we have
\[
 -1\le w_q(t)\le W(t):=\frac{41t^3-100}{59t^7},\qquad
 W(t)\le a:=.0431,\qquad tW(t)\le b:=.0713.
\]
The first inequality follows by comparison with $w_0$. Terminating decimals used as bounds are exact rationals. For the last two inequalities clear denominators and test univariate signs as specified in Section~\ref{sec:pair}.

Reflect by $x\mapsto e-x$ if necessary so that $0$ is a nearer anchor. This preserves the work because the velocities change sign. Write $h=-\ip xe$, $u=\norm x^2$, $v=\norm{x-e}^2=u+2h+1$. Then $h\ge-1/2$, $u\ge\max(1,h^2)$, $v\ge2(h+1)$. Direct substitution gives
\begin{align*}
 F(x,0)+F(x,e)&=w_q(u)(1220u+f(h))+w_q(v)(1220v+g(h)),\\
 f(h)&=6240h^2-6270h,\quad g(h)=6240(h+1)^2+6270(h+1).
\end{align*}
Since $g(h)\ge0$ and $h+1\le v/2$, the far term is bounded by
\[
 \max\left(0,\frac{(41v^3-100)(4355+1560v)}{59v^6}\right).
\]
The following far bounds result from the same sign test, using only the listed lower bound on $v$.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Lower bound on $v$&1&2&$13/5$&$14/5$&4&$11/2$\\
Upper bound on far term&602&460&290&246&112&54\\ \bottomrule
\end{tabular}
\end{center}
\hd{Sites outside the slab}
For $h\ge0$ the last five columns correspond, in order, to the intervals cut at $.3,.4,1,7/4$. On the first three, $f\le0$ and $1220+f(h)\ge-M$ with $M=100,290,356$, respectively. For $w_q(u)<0$ the negative part of the bracket is at most $M$, and otherwise the near term is at most $1220b$. Thus the same values of $M$ work since $w_q(u)\ge-1$ and $1220b<87$. On $[1,7/4]$ the bracket is positive and $f\le8140$, giving $1220b+8140a<440$. Beyond $7/4$ the bracket lies between $0$ and $7460u$, giving $7460b<532$. Each sum of corresponding near and far bounds is at most $602$.

\hd{Sites between the anchors}
For $-1/2\le h\le0$ the near term is nonpositive if $u\le4/3$. Otherwise the sum is at most $2440b+af(h)+w_q(v)g(h)$. We show the last two terms total at most $426$, enough since $2440b+426<602$.

We have $f\le4695$, $g\le12510$. This suffices if $w_q(v)\le0$ or $v\ge5/2$, since $W(v)\le.016$ on that last interval. In the remaining range bound $w_q(v)$ by $W(v)>0$. The function $af(h)+W(v)g(h)$ is convex in $h$ for fixed $v$. Use the endpoints of $[-1/2,v/2-7/6]$, which contains $h$ since $u>4/3$. The left endpoint gives at most $9390a$. At the right endpoint the sign test on $4/3\le v\le5/2$ gives the required $426$. This proves~\eqref{eq:site}.

\subsection{The interaction of two external sites}\label{sec:pair}
Set $u=z^2$. We have $0\le u\le t$, $t\ge1$. The work is $w_q(t)(1220t+6240u)$, so the bound by $W(t)$ reduces~\eqref{eq:pair} to
\begin{align*}
 L(t,u)&\ge C t^7 \cos(249z/100),\qquad C=480\cdot300^3\cdot59,\\
 L(t,u)&=\bigl(195\cdot59t^7-(41t^3-100)(1220t+6240u)\bigr)(300+119t-98u)^3 .
\end{align*}
All factors used to clear denominators are positive. Put $x_0=9/5$ and
\[
 C_n(u)=\sum_{j=0}^n\frac{\bigl(-(249/100)^2u\bigr)^j}{(2j)!}.
\]
Use the upper bounds $C_6(u)$ on $[0,x_0]$ and $C_{10}(u)$ on $[x_0,6]$. In each case the first omitted term is nonpositive and the absolute values in the tail decrease. Indeed $(249/100)^2x_0<15\cdot16$ and $(249/100)^2\,6<23\cdot24$.

\hd{Central interval}
Set $P(t,u)=L(t,u)-Ct^7 C_6(u)$. Check each of the seven coefficients in $y$ of
\[
  (1+y)^6 P\left(t,\frac{x_0 y}{1+y}\right)
\]
is positive on $1\le t<\infty$. Thus $P$ is positive on $[0,x_0)$ in the second variable. The leading coefficient gives the right endpoint $u=x_0$.

\hd{Tail}
Put $L_0(u)=L(u,u)/u$, a polynomial. Expand
\[
 L(u+s,u)u^6-L_0(u)(u+s)^7,\qquad u=x_0+y,
\]
in $s,y$. All $115$ nonzero coefficients are positive. For $t\ge u\ge x_0$ this gives $L(t,u)/t^7\ge L_0(u)/u^6$. It remains to check the following two univariate tests,
\[
 \begin{array}{rcll}
 L_0(u)-Cu^6C_{10}(u)&>&0 & (x_0\le u\le6),\\
 L_0(u)-Cu^6&>&0 &(6\le u).
 \end{array}
\]
This completes~\eqref{eq:pair} and the separation lemma.

\hd{Finite sign tests}
For every strict polynomial inequality in Sections~\ref{sec:site} and~\ref{sec:pair}, orient it as $p>0$. Check the value at the left endpoint, then check that the Sturm variation count is unchanged at the right endpoint. For $+\infty$ take signs of leading coefficients. Start with $p,p'$ and append the negatives of successive remainders until the next remainder vanishes. Omit zero entries in each sign list. The file \code{bond-check.py} gives all $22$ root counts and the bivariate expansion in exact arithmetic. The Lean proofs use polynomial identities and interval bounds directly.

\section{A sharp estimate in an annulus}\label{sec:ring}
Designate one atom as center. Let $r_i$ and $u_i$ be the physical radii and unit directions of the other twelve points relative to it, and put $t_{ij}=\ip{u_i}{u_j}$. Throughout Section~\ref{sec:ring} the indices $i,j$ range over these twelve points.
\begin{proposition}[Radial spread]\label{prop:ann}
Assume $m_0=13/20\le w_i=(\rho/r_i)^6\le M_0=21/10$ for every satellite. Then
\[
 E(X)+K\ \ge\ 10\sum_{i<j} e_{ij}^2,\qquad
 e_{ij}=\frac{(r_i-r_j)^2}{2r_i r_j}.
\]
The estimate applies without a stationarity hypothesis.
\end{proposition}
Here $e_{ij}=\cosh(\log(r_i/r_j))-1$. Thus the right side vanishes precisely when all the radii agree. It does not prescribe their common value.

\hd{Angular positivity}
Let $P_\ell$ be the Legendre polynomial normalized by $P_\ell(1)=1$. The matrix $[P_\ell(t_{ij})]$ is positive semidefinite for every degree used below. For a direct check write $u_i=(x_i',y_i',z_i')$, $w_i'=x_i'+\iu y_i'$. The addition formula gives
\[
 P_\ell(t_{ij})=P_\ell(z_i')P_\ell(z_j')+
 2\sum_{k=1}^\ell\frac{(\ell-k)!}{(\ell+k)!}
 P_\ell^{(k)}(z_i')P_\ell^{(k)}(z_j')
 \operatorname{Re}\big((w_i')^k\overline{(w_j')^k}\big).
\]
Here the superscripts denote derivatives. For $\ell=0,\ldots,5$ this identity can also be verified by expansion using $(x_i')^2+(y_i')^2=1-(z_i')^2$. Every term is a Gram matrix, since the real part of a complex product with conjugation is a real inner product in two dimensions.

\hd{Using the integer angle count}
Set $\theta=26/125$, $J(t)=\one_{\{t\ge\theta\}}$, $N=\sum_{i<j}J(t_{ij})$. Choose branch $m=29$ if $N\le29$ and $m=30$ otherwise. The coefficients in Section~\ref{sec:rad} have $L<0$ for $m=29$ and $L>0$ for $m=30$. Since $N$ is an integer, $L(N-m)\ge0$ in either case. On the icosahedron $N=30$ by Figure~\ref{fig:geometry}, so only the second branch has to be sharp. For the four degrees $2,\ldots,5$ use vectors $P(t)=(P_\ell(t))_\ell$, $c,A,C$ and define
\begin{align*}
 H(w,v)&=c+A(w+v-2)+C(w-1)(v-1),\\
 R(w,v,t)&=H(w,v)\cdot P(t)+\tfrac1{22}\sum_\ell(H_\ell(w,w)+H_\ell(v,v)),\\
 U(s,y)&=4(B^2s^2/y^6-Bs/y^3).
\end{align*}
The $2\times2$ matrices with rows $(c_\ell,A_\ell)$ and $(A_\ell,C_\ell)$ have positive first minor and determinant in both branches. Hence $H_\ell$ is a Gram kernel on the features $(1,w-1)$. Multiplying by $P_\ell(t)$ preserves positivity. The sum of $R$ over unordered pairs is half the sum of $H(w_i,w_j)\cdot P(t_{ij})$ over all ordered pairs with diagonal, so it is nonnegative.

For a pair abbreviate $w=w_i$, $v=w_j$, $t=t_{ij}$ and $e=e_{ij}$. Our target is
\begin{equation}\label{eq:ann}
 v_{\rm LJ}(d_{ij})+\frac{U(w,1)+U(v,1)}{11}+\frac K{66}
   -L(J(t)-m/66)-R(w,v,t)\ \ge\ 10e^2 ,
\end{equation}
where $v_{\rm LJ}$ denotes the original pair potential. Summing proves the bound, since $U(w_i,1)$ is the center interaction and appears with total weight one.

\par\Needspace{8\baselineskip}
\subsection{Controlling unequal radii}\label{sec:rad}
\noindent
The entries in each vector run from $\ell=2$ through $5$. The two branches have different roles. At $w=v=1$ the equality constraints are linear in $c$ and $L$, while radial derivatives also involve $A$. The entries of $C$ affect the quadratic remainder and positivity. The explicit checks below suffice to verify the choice. In branch $29$ use
\begin{align*}
 L&=-302701/10^6,\qquad F_0=57/1000,\\
 c&=(569199,714590,411591,104550)/10^6,\\
 A&=(95148,-50091,-179179,-79752)/10^6,\quad
 C=(20950,352,7810,6090)/10^5 .
\end{align*}
In branch $30$ take $L=103/200$, $F_0=134/1000$, and
\begin{align*}
 c_2&=\tfrac{307181395}{378030249}+\tfrac{5(1+\sqrt5)}{21}L,
 &c_3&=\tfrac{1268082835}{1134090747}+\tfrac{\sqrt5}{2}L,\\
 c_4&=\tfrac{32258585}{42003361}+\tfrac{5(1+\sqrt5)}{28}L,
 &c_5&=\tfrac{306184625}{1134090747},\\
 A&=\left(\tfrac{691142471}{4200336100},-\tfrac{218317163}{47253781125},-\tfrac{19}{100},-\tfrac1{15}\right),
 &C&=(80,1,34,17)/1000.
\end{align*}

\hd{Geometric and arithmetic means}
For a satellite pair set $u=(w+v)/2$, $s=\sqrt{wv}$, $d=(w-v)/2$, $y=2-2t$. Thus $m_0\le s\le M_0$ and $d^2=(u-s)(u+s)$. The law of cosines and the triple-angle identity give
\[
 v_{\rm LJ}(d_{ij})=U(s,y+2e),\qquad u-s=se(3+2e)^2\ge9se.
\]
Indeed, with $x$ the ratio of the larger radius to the smaller, $1+e=(x+x^{-1})/2$ and $u/s=(x^3+x^{-3})/2$. Since $x^6\le M_0/m_0<(61/50)^6$, we have $e\le h_1=1/50$. If $s<1$, use $m_0x^3\le s$ and $m_0(7/6)^3>1$ to get $x<7/6$ and $e\le h=3/250$.

\hd{An exact remainder}
Write $p_\ell(t)=P_\ell(t)+1/11$, $T(s,t)=H(s,s)\cdot p(t)$, and
\begin{align*}
 G(s,t,z,j)&=U(s,z)+2U(s,1)/11+K/66-L(j-m/66)-T(s,t),\\
 f&=(16B^2-2\textstyle\sum_\ell C_\ell)/11,\qquad g(t)=-8B/11-2(A-C)\cdot p(t),\\
 F(s,t)&=2sf+g(t),\qquad D_*(s)=F_0+2f(s-m_0).
\end{align*}
The radial numerator $U(w,1)+U(v,1)-2U(s,1)$ equals $16B^2d^2-8B(u-s)$. The change in $R$ from $R(s,s,t)$ is $2(A-C)\cdot p(t)(u-s)+2d^2\sum_\ell C_\ell/11$. Consequently the left side of~\eqref{eq:ann} is exactly
\begin{equation}\label{eq:gap}
 G(s,t,y+2e,J(t))+F(s,t)(u-s)+f(u-s)^2 .
\end{equation}
In both branches $f>1/3$, so $f(u-s)^2\ge(9m_0)^2 e^2/3\ge10e^2$. It suffices to show that the first two terms of~\eqref{eq:gap} sum to a nonnegative number. This separation of the square will also identify equal radii at a minimum.

\subsection{Univariate sign certificates}\label{sec:sign}
Put $b=77/250$ and $a=273/500$. We list the checks first and give the exact procedure for verifying them below. In each branch they imply $F(s,t)>0$ for $s\ge m_0$, $-1\le t\le1$.
\begin{enumerate}
\item Test $F(m_0,t)>0$ on $[-1,1]$ and $F(m_0,t)-F_0>0$ on $[3/10,a]$. On $[b-h_1,a]$ test positivity of the derivatives of orders $0,1,2$ in $s$ of $9sD_*(s)-\partial_t T(s,t)$ at $s=m_0$. This quadratic is then positive for all $s\ge m_0$.
\item With $z=2-2t$ write $Q_j=z^6 G(s,t,z,j)=A_j s^2+B_j s+C_j$. On $[-1,\theta]$ for $j=0$ and $[\theta,a]$ for $j=1$, test
\[
 A_j>0,\qquad \frac{4A_j C_j-B_j^2}{z^6 Z_j}>0 .
\]
Use $Z_j=1$ in branch $29$. In branch $30$ use $Z_0=(1+t)(t+1/\sqrt5)^2$, $Z_1=(t-1/\sqrt5)^2$. The divisions are exact in the polynomial ring. At every zero of $Z_j$, substitution gives $Q_j(1)=Q_j'(1)=0$ in $s$. Thus $G\ge0$ here, with equality possible only in branch $30$ at $s=1$ and a zero of $Z_j$.
\item On $[a,1]$ take $z=2-2t+2h$, $Q=z^6G(s,t,z,1)$ and $A_*=\partial_s^2Q/2$. Test $A_*>0$ and test the value and slope of the affine polynomial $Q-A_*(s-m_0-1/25)^2$ at $s=m_0$ for strict positivity. Hence $Q>0$ for $s\ge m_0$. With $h_1$ replacing $h$, test positivity of the derivatives of orders $0,1,2$ of $Q$ at $s=1$, enough for $s\ge1$.
\end{enumerate}
\hd{Applying the checks}
For $t\le b$ we have $y^3\ge(2-2b)^3>2BM_0$, so $U(s,z)$ increases for $z\ge y$. Apply test 2 at $t$.

For $b\le t\le a$ set $\tau=t-e\ge b-h_1>\theta$. Both indicators are one. By test 1,
$T(s,t)-T(s,\tau)\le9sD_*(s)e\le F(s,t)(u-s)$.
Now $y+2e=2-2\tau$, so test 2 at $\tau$ suffices.

For $t\ge a$ use $H_*=h$ if $s<1$, and $H_*=h_1$ otherwise. In each case $(y+2H_*)^3<2Bs$. Thus $U$ decreases up to $y+2H_*$ and test 3 applies. This proves~\eqref{eq:ann} and hence Proposition~\ref{prop:ann}.

\hd{Finite checks over the quadratic field}
For each degree-$n$ polynomial $p$ on $[l,r]$ check that $(1+x)^np((l+rx)/(1+x))$ has all $n+1$ coefficients strictly positive, comparing $a+b\sqrt5$ by signs and rational squares. The following interior cuts suffice. Other tests require none.
{\small
\begin{center}
\begin{tabular}{@{}cll@{}}\toprule
Branch & Test & Cuts\\ \midrule
29 & $F$ & $-1/2,0,1/2,5/8,3/4$\\
30 & $F$ & $-1/2,0,1/2,5/8,11/16,3/4$\\
29 & quotients $j=0,1$ & $-.849,-.698,-.396,-.094$ \quad and \quad $.377,.4615,.482625,.50375$\\
29, 30 & affine value & $.773$ \quad and \quad $.60275,.6595,.773$, respectively\\ \bottomrule
\end{tabular}
\end{center}}

\section{Finding a central particle}\label{sec:median}
In this section fix an injective $X$ with $\operatorname{diam}X\le27/2$ and $d_{ij}^6\ge41/50$ for all distinct $i,j$. These inequalities hold at a global minimizer by Lemmas~\ref{lem:diam} and~\ref{lem:bond}. They also let us prove the following statement without assuming that $X$ is stationary.
\begin{proposition}\label{prop:find}
Under these two geometric hypotheses, either there exists a site satisfying the annular hypothesis of Proposition~\ref{prop:ann}, or $\Delta(X)\ge78\cdot 10^{-7}$.
\end{proposition}
All thirteen points participate in the proof.

\hd{Choosing the origin}
Let $\epsilon=11/25$. This choice satisfies $2\epsilon<111/125$, the sum-of-radii bound used below. For $z$ in the closed ball of radius $27/2$ about $x_1$ set $R_i(z)=\norm{x_i-z}$. Minimize the continuous function
\[
 \Phi(z)=\sum_i\left(\frac{R_i(z)^2}{b_i(z)}+b_i(z)\right),
 \qquad b_i(z)=\max\{\rho\epsilon,R_i(z)\}.
\]
For fixed $R\ge0$ the choice $b=\max(\rho\epsilon,R)$ minimizes $R^2/b+b$ over $b\ge\rho\epsilon$. Thus if $o$ minimizes $\Phi$, it also minimizes the expression with all $b_i$ frozen at $b_i(o)$. Completing the square shows the unique minimizer for the frozen expression is
\[
 \frac{\sum_i x_i/b_i(o)}{\sum_i1/b_i(o)}.
\]
This barycenter lies in the ball by the diameter hypothesis and convexity, so it equals $o$. In fact $\norm{x_i-o}\le27/2$ for every $i$, by the same convexity argument around each site.

Set $x_i=o+\rho r_i u_i$ for unit $u_i$, choosing one arbitrarily at radius zero. Radii are now dimensionless. Since $(27/2)/\rho<13$, we obtain the key balance
\begin{equation}\label{eq:balance}
 0\le r_i\le13,\qquad \eta_i=\frac{r_i}{\max(\epsilon,r_i)},\qquad \sum_i\eta_i u_i=0.
\end{equation}
A particle at the origin has zero weight, so its chosen direction has no effect on this identity.

\hd{Separation and the exceptional site}
Write $t_{ij}=\ip{u_i}{u_j}$ and define
\[
 D_{ij}=r_i^2+r_j^2-2r_ir_j t_{ij}=d_{ij}^2/\rho^2,\qquad
 V(D)=4(B^2/D^6-B/D^3).
\]
The physical interaction is $V(D_{ij})$. For distinct sites, the separation hypothesis gives $D_{ij}^3=Bd_{ij}^6\ge41B/50>(79/100)^3$, so $r_i+r_j\ge\sqrt{D_{ij}}>111/125$. Hence at most one site has $r_i<\epsilon$. Call it exceptional when present.

If the exceptional site $c$ has $D_{cj}^3<20/13$ for all $j\ne c$, then
\[
 13/20< D_{cj}^{-3}=(\rho/d_{cj})^6 \le 50/(41B)<21/10.
\]
This is exactly the annular case centered at the atom $x_c$. The new radii in Proposition~\ref{prop:ann} are the physical distances $d_{cj}$, measured from $x_c$.

\hd{Remaining alternatives} Either all sites are ordinary, or there is one exceptional site with at least one incident pair satisfying $D_{cj}^3\ge20/13$. In the second case call each such incident pair far. We will show that both alternatives imply $E(X)+K\ge78/10^7$. At a global minimum this would contradict~\eqref{eq:ico}.

\subsection{A strict bound in the two remaining cases}\label{sec:gram}
Select one entire row of the following table for the configuration. When the exceptional radius is $.160$ either adjoining row works. The ordinary lower bound $r_0$ follows from $r_i+r_j> .888$ in rows 1 and 2. Write $Q_0=10^{11}$.
\begin{center}
\begin{tabular}{@{}cccrrrr@{}}\toprule
Row & Exceptional interval & $r_0$ & $Q_0\lambda$ & Outer & Inner & Far\\ \midrule
0 & none & $.440$ & 0 & 1467 & --- & ---\\
1 & $[0,.160]$ & $.728$ & 16606897815 & 1668 & 364 & 160\\
2 & $[.160,.440]$ & $.448$ & 3222833137 & 1683 & 787 & 177\\ \bottomrule
\end{tabular}
\end{center}
The last columns give numbers of leaves checked after symmetry in seven verification trees. An outer pair has two ordinary endpoints. Assign a pair with one exceptional endpoint to the far block if $D_{ij}^3\ge20/13$, and to the inner block otherwise.

\hd{A balanced harmonic bound}
The cancellation used here is available for any number of particles. It allows a first-degree term of either sign, which is useful when the pair potential is not monotone.
\begin{lemma}\label{lem:balance}
Let $u_1,\ldots,u_n$ be unit vectors in $\R^3$, with $n\ge2$ and $\sum_i\eta_i u_i=0$ for real $\eta_i$. Write $t_{ij}=\ip{u_i}{u_j}$. Given arbitrary real numbers $g_i$ and finitely many real features $f_{\ell k,i}$, put
\begin{align*}
 p_{ij}&=\sum_{\ell,k} P_\ell(t_{ij})f_{\ell k,i} f_{\ell k,j}
                    +t_{ij}(\eta_i g_j+g_i\eta_j),\\
 S_{ij}&=p_{ij}+\frac{p_{ii}+p_{jj}}{2(n-1)} .
\end{align*}
Then $\sum_{i<j}S_{ij}\ge0$.
\end{lemma}
\begin{proof}
Each fixed $\ell,k$ contributes a nonnegative amount to $\sum_{i,j}p_{ij}$ by the addition formula in Section~\ref{sec:ring}. The mixed term contributes
$2\ip{\sum_i\eta_i u_i}{\sum_j g_j u_j}=0$.
Each diagonal occurs $n-1$ times in the correction, so the sum in the assertion is half of the ordered sum, including its diagonal.
\end{proof}
Apply Lemma~\ref{lem:balance} with $n=13$, hence $2(n-1)=24$, and with the weights in~\eqref{eq:balance}. Each row specifies features $f_{\ell k,i}$ for $0\le\ell\le5$, $0\le k\le6$, and functions $g_i,\alpha_i$ of the radius, as described in Section~\ref{sec:roots}.

\hd{Counting incidence}
In row 0 put $Q_{ij}=0$. In the other rows put $\beta_i=\one_{\{i=c\}}-1/12$ and
\[
 Q_{ij}=\beta_j\alpha_i+\beta_i\alpha_j+
       \lambda\bigl(\one_{\{\text{far pair}\}}-1/78\bigr).
\]
For ordinary $i$ we have $\sum_{j\ne i}\beta_j=0$, and $\alpha_c=0$. Hence the first two terms sum to zero over pairs. The last term has nonnegative sum because $\lambda\ge0$ and at least one pair is far.

\hd{Seven scalar inequalities} For each pair in its assigned block we certify
\begin{equation}\label{eq:strict}
 V(D)+J\ \ge\ 10^{-7},\qquad J=K/78-S_{ij}-Q_{ij},\qquad D=D_{ij}.
\end{equation}
Use $D\ge d_0=.79$ in outer and inner blocks, $D\ge d_1=1.154415$ in far blocks since $d_1^3<20/13$. Inner blocks set the indicator to zero and far blocks to one. In particular each test is made on a domain containing all the pairs assigned to it.
Summing~\eqref{eq:strict} gives $E(X)+K\ge78/10^7$. Thus it remains to verify these inequalities over the indicated continuous domains.

\section{Verification on seven three-dimensional domains}\label{sec:roots}
The supplement contains the integer data in two equivalent forms, embedded in \code{LJ13.lean} and unpacked in the directory \code{verification}. The file \code{harmonic-compact-gram.json} supplies the radial features, coefficients and intervals. The file \code{harmonic-compact-lines.json} supplies the subdivision trees and affine lower bounds. To explain the check, write $D$ and $J$ in~\eqref{eq:strict} over a common positive denominator. An affine lower bound for $V$ then turns the inequality into a polynomial sign test. This avoids raising the full trivariate distance polynomial to the sixth power.

\hd{Maps to the unit cube}
Use one coordinate $x\in[0,1]$ for each radius. In an ordinary coordinate put
\[
 c_0=\frac{r_0+1/4}{13+1/4},\quad
 r(x)=\frac{r_0(1-x)+13c_0 x}{(1-x)+c_0 x},\quad
 x=\frac{r-r_0}{(r-r_0)+(13-r)c_0}.
\]
On the exceptional interval $[a,b]$ take $r(x)=a(1-x)+bx$ and place this variable first in a mixed pair. Use $t=2z-1$ for the cosine. Write $x,y,z$ for the three coordinates of the cube.

The table stores $a,b,r_0$ in thousandths. All other entries are divided by $Q_0$. A vector of length $n+1$ is interpreted in the normalized Bernstein basis
\[
 b_i^n(x)=\binom ni x^i(1-x)^{n-i},\qquad 0\le i\le n .
\]
Use \code{fs[l][k]} and \code{gs} for the ordinary $f_{\ell k}$ and $g$ of degree five, and \code{alpha} for $\alpha$ of degree nine. For an exceptional point use the affine data \code{fc[l][k]} and \code{gc}, with $\alpha=0$. In row 0 all $\alpha$ vanish. The balance weight $\eta$ is $1$ on ordinary radii and $r/\epsilon$ on the exceptional interval.

\hd{Three coefficient arrays}
Write $r(x)=R/U$, $r(y)=S/Y$ with each numerator and denominator above scaled by $53000$ (use denominator $1$ before scaling on the exceptional interval). Form
\begin{align*}
 W &= U^2Y^2,\qquad A=R^2Y^2+S^2U^2-2RUSY(2z-1),\\
 T &= WJ .
\end{align*}
Then $W>0$, $D=A/W$ and $J=T/W$. The degrees in $(x,y,z)$ are bounded by $(12,12,5)$ on outer blocks and $(2,12,5)$ otherwise. Indeed, a diagonal square has radial degree at most ten or two, and an exceptional denominator is constant.

Use unnormalized powers $x^i(1-x)^{n-i}$ for multiplication by convolution. Elevate degree by multiplying by powers of $x+(1-x)$. The unnormalized coefficients of $P_\ell(2z-1)$ before elevation are $(-1)^{\ell-i}\binom\ell i^2$ by direct expansion.

The common multiple $24\cdot13\cdot6481\cdot11Q_0^2$ clears the scalar denominators, including the factor from $\eta$ since $11Q_0\,a/\epsilon$ and $11Q_0\,b/\epsilon$ are integers. Convert each axis to normalized coefficients by multiplying index $i$ by $L_n/\binom ni$, where $L_2=2$, $L_5=10$, $L_{12}=27720$. All three arrays acquire the same positive scale. Every $W$ coefficient is positive.

\subsection{Subdivision and affine lower bounds}\label{sec:tree}
Each tree is a prefix list. Tags $0,1,2$ split the indicated coordinate $x,y,z$ at its midpoint and carry the left then the right subtree. For one line of $n+1$ Bernstein coefficients replace adjacent entries by their averages repeatedly. The first and last entries of each stage give the left and reversed right controls, by the binomial theorem. Multiply both children of all three arrays by $2^n$ to keep integers. This computes the same functions on the two half cubes, up to a common positive scale.

\hd{Removing empty boxes}
For outer pairs it suffices to check $x\le y$ by symmetry. Assign each midpoint to its left child. A box whose lower $x$ endpoint is at least the upper $y$ endpoint is then unnecessary (tag 3). Indeed a positive lower endpoint is open, and the upper $y$ endpoint is positive. For tag 4 check $A_i<d_* W_i$ at every control index $i$, with $d_*$ the applicable cutoff $d_0$ or $d_1$. Nonnegative Bernstein weights then exclude the entire box.

\hd{A worked leaf}
In the far block of row $2$ the data start with $1,1,2,8$. Three left children cut $y$ twice and $z$ once, leaving $[0,1]\times[0,1/4]\times[0,1/2]$. Tag $8$ uses the line and interval
\[
  \ell(D)=6.5296332286-6.4914925240D,\qquad 1.154415\le D\le 1.2201555 .
\]
The lower endpoint comes from the far cutoff. The upper endpoint follows from the controls of $A$ and $W$. There are $3\cdot13\cdot6=234$ controls in this box. The minimum of
$\lfloor10^{10}(T_i+aW_i+bA_i)/W_i\rfloor$ is $10004$ for the displayed intercept $a$ and slope $b$. The script \code{verification/example.py} reproduces this calculation.

\hd{Lower lines on the remaining boxes}
Use $\ell(D)=a+bD$. The following table gives the fields after each tag. Store $L,H$ in units of $10^{-7}$, $z_0$ in units of $10^{-8}$ and $a,b$ in units of $10^{-10}$. Every required bound $L\le D\le H$ is checked by comparing $A_i$ with $LW_i$ or $HW_i$ for all $i$, unless the lower cutoff already implies it.
{\small\begin{center}
\begin{tabular}{@{}cll@{}}\toprule
Tag & Fields & Tests and conventions\\ \midrule
5 & none & $a=-1,\ b=0$\\
6 & $L,a$ & $D\ge L>0,\ L^3\ge2B,\ a\le V(L),\ b=0$\\
7 & $H,a$ & $0<D\le H,\ H^3\le2B,\ a\le V(H),\ b=0$\\
8 & $L,H,a,b$ & $0<L\le D\le H,\ b\le V'(L),\ \ell(L)\le V(L),\ \ell(H)\le V(H)$\\
9 & $H,z_0,a,b$ & $0<D\le H,\ z_0>0,\ 2z_0^3\le7B,\ \ell(H)\le V(H)$\\
  & & $b\le V'(z_0),\ a\le V(z_0)-z_0V'(z_0)$\\ \bottomrule
\end{tabular}
\end{center}}
Indeed, $V\ge-1$ and
\[
 V'(D)=12B(D^3-2B)/D^7,\qquad V''(D)=24B(7B-2D^3)/D^8.
\]
Tags 6 and 7 use monotonicity. For tag 8 the difference $V-\ell$ increases in the convex part starting at $L$ and is concave thereafter, so its minimum is at an endpoint. This includes an interval wholly in the concave part. For tag 9 the line lies below the tangent throughout $D>0$. The tangent supports the convex part, and the test at $H$ handles the rest by concavity.

\hd{Final test} On each remaining leaf check all normalized controls
$T_i+(a-10^{-7})W_i+bA_i\ge0$.
This proves~\eqref{eq:strict} by division by $W$. The integer replay of all seven trees has 226 symmetry skips and 6306 other leaves. There are $65$ leaves excluded by the distance cutoff and $6241$ supported by a lower line. On those supported leaves, the smallest value of $\lfloor10^{10}(T_i+aW_i+bA_i)/W_i\rfloor$ is 9999, above the required 1000. The Lean implementation subtracts $W/10^7$ once at the root. This completes Proposition~\ref{prop:find}.

\section{Equality and the icosahedral geometry}\label{sec:rigid}
\begin{proof}[Proof of Corollary~\ref{thm:near}]
The strict bound on $\Delta(X)$ excludes the second alternative of Proposition~\ref{prop:find}. At the resulting site, Proposition~\ref{prop:ann} gives~\eqref{eq:local}. The inequality controls the fourth power of a relative radial difference. For example, $r_i/r_j\ge1.043$ would give
\[
 10e_{ij}^2\ge 10\left(\frac{.043^2}{2(1.043)}\right)^2>78\cdot10^{-7}
\]
by monotonicity of $z+1/z$ for $z\ge1$. Thus the largest satellite radius is less than $1.043$ times the smallest.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take any global minimizer, whose existence was established in Section~\ref{sec:compact}. Its energy is at most $-K$ by~\eqref{eq:ico}. Proposition~\ref{prop:find} forces the annular case about an actual atom. Thus Proposition~\ref{prop:ann} gives $E\ge-K$ and every $e_{ij}=0$. We have proved the global bound, and all twelve satellite radii coincide.

Return to the physical radii and notation of Section~\ref{sec:ring}. Let $s_{ij}$ denote the left side of~\eqref{eq:ann} minus $10e_{ij}^2$. Then
\[
 0=E+K=\sum_{i<j}s_{ij}+L(N-m)+\sum_{i<j}R(w_i,w_j,t_{ij}).
\]
All three terms on the right are nonnegative. Hence every $s_{ij}=0$. With $e=0$ they reduce to the scalar inequalities of Section~\ref{sec:sign}. Test 3 rules out $t\ge a$ and test 2 forces branch $30$, $s=1$, and
\begin{equation}\label{eq:angles}
 r_i=\rho,\qquad t_{ij}\in\{-1,-p,p\},\qquad p=1/\sqrt5\qquad(i\ne j).
\end{equation}
Appendix~\ref{sec:hermite} gives the alternative argument used in Lean to pass from equal radii to~\eqref{eq:angles}.

\hd{Three reference directions}
Translate the central atom to zero and divide by $\rho$. The twelve distinct unit vectors occupy at least six unoriented lines. Pick representatives of four lines and orient three so their inner products with the first, $A$, are positive. If all three mutual products within the remaining triple $B,C,D$ were negative, then $\norm{B+C+D-A}^2=4-12p<0$. Hence we can select three signed representatives $A,B,C$ with every mutual product $p$. Their signs need not correspond to occupied sites.

Their Gram matrix $(1-p)I+p\one\one^\mathsf T$ is positive definite. For any $X$ write $v_X=(\ip XA,\ip XB,\ip XC)$. Inverting this matrix gives
\[
 (1-p)(1+2p)\ip XY =
 (1+2p)\ip{v_X}{v_Y}-p\left(\textstyle\sum_i v_{X,i}\right)
                           \left(\textstyle\sum_i v_{Y,i}\right).
\]
A shell point on one of the three axes has a signature among the six signed Gram rows. Any occupied direction outside those axes has three entries $\pm p$. The two constant patterns would give squared norm $3p^2/(1+2p)<1$. Exactly six other patterns remain. Since a signature determines the vector, all twelve possibilities occur.

\hd{Realizing the correspondence in space}
The model of Section~\ref{sec:compact} has the same angular products, so applying the same argument there gives exactly the same twelve signatures. Match them and the two centers. The inverse Gram formula recovers all inner products and hence every distance after rescaling.

One can map the signed bases directly by an orthogonal map. More generally, translate a matched pair to the origin so the two Gram matrices agree. Align vectors successively. If the current image $v$ differs from the target $w$, reflect in $(v-w)^\perp$. Equal norms send $v$ to $w$, and the Gram equalities keep all earlier vectors fixed. Undoing the translations gives a single affine isometry, as required. Conversely, isometries and permutations preserve all pair energies. \end{proof}

\appendix
\section{An independent check on the common sphere}\label{sec:hermite}
The preceding argument reads off the equality cases of the annular inequalities. The formal proof instead takes the following route once the twelve radii coincide. It uses only stationarity at the central site. Let $R>0$ be the common radius, $b=R^{-6}$, $k=R^2/\rho^2=(B/b)^{1/3}$. Then
\[
 E=12V(k)+\sum_{i<j}V(2k(1-t_{ij})),\qquad (1-2b)\sum_i u_i=0 .
\]
The second relation follows from differentiation at the center. For $h(t)=\sum_{\ell=0}^5 c_\ell P_\ell(t)$ with $c_2,\ldots,c_5\ge0$, Section~\ref{sec:ring} implies
\begin{equation}\label{eq:LP}
 \sum_{i<j}h(t_{ij})\ge72c_0-6h(1)
 \qquad\text{if }c_1\ge0\text{ or }\sum_i u_i=0 .
\end{equation}

\hd{The Hermite minorant}
Assume $b\ge3/10$ and $b\ne1/2$. Then $0<k<32/25$ and the directions sum to zero. Define the polynomial $H$ by
\begin{align*}
 H(s)=-\frac{379}{96775743744}\big(&8259975s^5-118811400s^4+647842240s^3\\
 &-1618195200s^2+1684763904s-342473984\big).
\end{align*}
Direct multiplication gives
\[
 V(s)-H(s)=\frac{379(s-4)^2(5(s-2)^2-4)^2}{96775743744s^6}\,P_*(s)
\]
where $P_*(s)=330399s^5+533928s^4+623680s^3+533632s^2+291072s+97024$. Thus it suffices to bound $h(t)=H(2k(1-t))$. Expand in Legendre polynomials. On $[0,32/25]$ check positivity of $c_\ell(k)/k^\ell$ after cancellation for $\ell=2,\ldots,5$ by the coefficient test of Section~\ref{sec:sign}, splitting only $\ell=2$ at $16/25$. In addition,
\[
 \frac{k^6}{(k-1)^2}\left(12V(k)+72c_0(k)-6H(0)+K\right)
\]
extends after cancellation at $k=1$ to a degree-nine polynomial with all Bernstein coefficients positive on that interval. Thus equality in the energy bound requires $k=1$ and every pair to be a contact point of $H$ with $V$, giving~\eqref{eq:angles}.

\hd{Two exceptional ranges}
For $0<b<3/10$ take $h(t)=-11/20-29t/30+t^3/2$. For $t\le14/25$ the pair energy decreases with $b$ up to $3/10$ because $(2-2t)^3>3/5$. At $3/10$ it exceeds $h(t)$ there. For $t\ge14/25$ we have $h(t)<-1$. Using $\sum_{i<j}t_{ij}=-6$ and $\sum_{i<j}t_{ij}^3\ge-6$ from the tensor cube Gram matrix yields $E+K\ge242001/324050>0$.

For $b=1/2$ use $1000h=-229+761P_2+1098P_3+754P_4+233P_5$. It lies strictly below the pair energy on $[-1,1)$, and~\eqref{eq:LP} gives $E+K\ge88661/648100>0$. The univariate comparisons in both ranges use the root test of Section~\ref{sec:pair} after clearing $(2-2t)^6$ where needed.

\section{Construction and verification of the certificates}\label{sec:repro}
\subsection{Finding the radial features}
The pointwise inequalities in Section~\ref{sec:gram} are affine in a radial Gram matrix for each angular degree. The following description explains how candidate matrices were found. Only the final integer tables enter the sign proofs.

For an ordinary radius, the coordinate $x$ in Section~\ref{sec:roots} is the increasing affine rescaling of $r/(r+1/4)$ to $[0,1]$. For each degree $\ell$ the ordinary radial basis was $P_j(2x-1)$, $0\le j\le5$. In rows with an exceptional site the basis was augmented by two affine endpoint functions supported on the exceptional interval, and the incidence correction used an ordinary polynomial of degree nine. In degree one, the first ordinary basis function, extended by $r/\epsilon$ on the exceptional interval, was $\eta$. Only the complementary principal block was constrained to be positive semidefinite. Indeed, a matrix with free first row and column decomposes as
\[
  \begin{pmatrix}a&b^\mathsf T\\ b&M\end{pmatrix}
  =
  \begin{pmatrix}0&0\\0&M\end{pmatrix}
  + e_1 v^\mathsf T+v e_1^\mathsf T,\qquad
  v=(a/2,b)^\mathsf T .
\]
Pairing the last two terms with the basis and multiplying by $P_1(t)=t$ produces exactly the mixed term of Lemma~\ref{lem:balance}. The freedom to choose $a$ and $b$ without a sign constraint is the reason for introducing the smoothed median.

Each row was searched independently, using one set of coefficients for all its pair types. A finite grid problem maximized the common margin with a quadratic penalty on high radial degrees. Newton steps used a logarithmic barrier for scalar inequalities and a log-determinant barrier for the matrix constraints. The penalty multipliers in row order were $.05,.005,.005$. A multistart constrained quasi-Newton search in two radii and one cosine then identified small residuals. Adding those locations to the grid refined the candidate. This search need not find the optimal margin and carries no claim of exhaustive coverage.

\subsection{Rationalization}
Matrix entries were rounded to multiples of $10^{-11}$ before symmetric elimination over the rationals. Elimination started with ordinary features. In rows with an exceptional site the final two-dimensional Schur complement can be dropped. To see why, let $A$ denote the positive definite ordinary block in the constrained part. Then
\[
 \begin{pmatrix}A&B_1\\B_1^\mathsf T&C\end{pmatrix}
 =
 \begin{pmatrix}I\\B_1^\mathsf T A^{-1}\end{pmatrix}
 A\begin{pmatrix}I&A^{-1}B_1\end{pmatrix}+
 \begin{pmatrix}0&0\\0&C-B_1^\mathsf T A^{-1}B_1\end{pmatrix}.
\]
Deleting a positive semidefinite last term preserves every ordinary--ordinary and ordinary--exceptional product. It can only reduce the diagonal adjustment for an exceptional point. There are no pairs of distinct exceptional sites. The remaining factors were converted to Bernstein form and their coefficients rounded to multiples of $10^{-11}$, using integer square comparisons for square roots of pivots. The resulting outer products are positive semidefinite by construction. All inequalities were checked after rounding, including those affected by the diagonal adjustment.

\subsection{Formal proof and independent arithmetic checks}
Theorem~\ref{thm:main} is proved in \code{LJ13.lean} with Mathlib. The file \code{Localization.lean} imports that module and proves Corollary~\ref{thm:near}. Both use the namespace \code{LJ13Plus}. The formal energy uses a double sum with an $i<j$ guard. The radial penalty counts ordered satellite pairs with zero diagonal. Its coefficient $5$ therefore agrees with $10$ in~\eqref{eq:local}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}\toprule
Mathematical statement & Lean declaration or file\\ \midrule
Scale and trial energy & \code{radius_six}, \code{ico_ground}\\
Existence and diameter & \code{attain_free}, \code{lj_diameter}\\
Separation at a minimizer & \code{lj_separated_strong}\\
Radial spread & \code{lj_box}, \code{lj_annular_stability}\\
Complementary estimate & \code{lj_median_exclusion}, \code{LJCert.verifiedBoxes}\\
Global inequality and attainment & \code{ground_lower}, \code{global_attainment}\\
Common sphere and angles & \code{min_shell}, \code{lj_shell_equal}\\
Classification of equality & \code{equality_iff}, \code{unique_ground_state}\\
Localization under geometric bounds & \code{near_ground_localization}\\\bottomrule
\end{tabular}
\end{center}

The original proof~\cite{pr} uses $22$ scalar domains. The revision~\cite{prunique} and this supplement use seven domains with a strict margin. All subdivision data are encoded in the Lean source. The $6532$ terminal boxes comprise $226$ symmetry omissions, $65$ distance exclusions and $6241$ boxes with a lower support. The maximum subdivision depth is $21$. In total, the tree tests involve $11\,458\,746$ individual coefficient comparisons. The proof packs signed coefficients into $448$-bit slots and checks the size bounds and the link to polynomial evaluation in Lean.

The build uses Lean 4.33.1 and the Mathlib revision
\code{0df444a360eaa60ab8c11dca51a86af692955474}.
The file \code{AuditLJ13.lean} restates the main result with explicit quantifiers and prints axiom dependencies. The audit reports only \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The proof uses the kernel for certificate evaluation. An additional implementation in Python checks the witness, polynomial inequalities, unpacked integer controls and their agreement with the Lean data. It does not check each logical inference in the paper.

\clearpage
\subsection{Reproducing the checks}
Run these commands from \code{anc/} in the source archive. The file \code{README.json} lists the dependencies and expected outputs. Start with Python 3.12 or later, with assertions enabled. The first three commands need only the standard library.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Command & What to check\\\midrule
\code{python verify.py files} & Check the file digests and Mathlib revision.\\
\code{python verification/example.py} & Reproduce the worked leaf and scalar comparisons.\\
\code{python verify.py tables -j 1} & Decode the seven trees and check the model and controls.\\
\code{python verify.py arithmetic -j 1} & Repeat the table checks and verify the polynomial signs.\\
\code{lake exe cache get} & Fetch the pinned dependencies and build cache.\\
\code{python verify.py lean -j 1} & Compile, audit seven declarations and replay both modules.\\
\bottomrule
\end{tabular}
\end{center}

\hd{Arithmetic}
Install SymPy 1.14.0 and mpmath 1.3.0 for the fourth command. The file \code{witness/pairs.csv} lists all $78$ pairs. In the columns with suffixes \code{_a} and \code{_b}, the two entries represent $a+b\sqrt5$. The squared distances are divided by $\rho^2$. The coordinates and other columns labeled \code{approx} are rounded for display. The checks use the exact values. The smallest scaled residual on a supported leaf is $9999$ (Section~\ref{sec:tree}).

\hd{Formal verification}
The last two commands require Git, Elan and the pinned toolchain. The first run needs access to the dependencies. The default replay starts with the installed Mathlib and checks the two local modules. To replay the imports as well, use \code{python verify.py lean -}\code{-fresh -j 1}. The proof reads no external search output. In particular the independent Python computation is not a premise of the Lean theorems.

\hd{Scope}
The formal proof of Theorem~\ref{thm:main} follows Appendix~\ref{sec:hermite} for the equality case. For Corollary~\ref{thm:near}, the formal conclusion is~\eqref{eq:local}. The factor $1.043$ in Section~\ref{sec:rigid} follows by scalar arithmetic, also checked by \code{example.py}.

\section*{Provenance and use of AI}
\addcontentsline{toc}{section}{Provenance and use of AI}
\markboth{Reproducibility and provenance}{Reproducibility and provenance}
The original question was proposed by \texttt{@rpinho}. The formal statement is credited to Adm Bin Harbi (\texttt{@0xnoag}), with an earlier submission credited to \texttt{@Kay0k1}~\cite{statement}. Both Lean proofs were merged on 28 December 2026 after submission under the account \texttt{@HenryHe520}~\cite{pr,prunique}. The Lean source preserves the relevant attributions and links for variations by \href{\gh/blob/a8804e3eb0849159befca41260cc4777c78abee8/reductions/lennard-jones-cluster-minimal-pair-distance.R3.lean}{\texttt{@drdedge}} and \href{\gh/blob/a8804e3eb0849159befca41260cc4777c78abee8/reductions/lennard-jones-cluster-minimal-pair-distance.R3.H2.R1.lean}{\texttt{@Gallium71}}, the positive-kernel approach to shortest bonds by \href{\gh/blob/8259ec092c35fed91c64e17534becb7416e26e5c/proofs/lennard-jones-cluster-minimal-pair-distance.R1.H1.lean}{\texttt{@sturdy4days}}, and a related thirteen-site comparison by \href{\gh/pull/381504}{\texttt{@bigdog69-lab}}.

\hd{Versions and verification}
An earlier text appeared on \href{https://doi.org/10.5281/zenodo.25867102}{Zenodo, v1, doi:10.5281/zenodo.25867102}. The present revision adds the standalone proof files and reproducibility materials, updates related work and clarifies the exposition. The main theorem and its hypotheses are unchanged. The additional file \code{Localization.lean} proves the conditional estimate and was not part of either public pull request.

\hd{Human and AI contributions}
Henry He selected the problem, helped design the proof strategy and checked the main theorem. Human review covered part of the work. It did not extend to every derivation or every line of the formal proof. OpenAI Codex (GPT-6) and its subagents contributed substantially to developing the argument, searching for and constructing exact certificates, writing the Lean proofs and verification scripts, comparing the literature and drafting the manuscript. The text was primarily AI-generated. The figure was computed from the icosahedral coordinates. The kernel checks the stated formal results relative to their definitions and axioms. The historical and bibliographic discussion falls outside those checks.

\end{document}